\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage{url}
\usepackage{cite}
\usepackage{booktabs}
\usepackage{float}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\hypersetup{pdfauthor={Rafael Amichis Luengo},pdftitle={The Odd Mesh Theorem (Verified in Lean)},pdfsubject={The discriminant of the lattice of lines of every Fermat surface of odd degree}}
\setlist{itemsep=0.2em,topsep=0.3em}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Pp}{\mathbb{P}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\aug}{\operatorname{aug}}
\newcommand{\pb}{\operatorname{pb}}
\newcommand{\fib}{\operatorname{fib}}
\newcommand{\SAT}{\mathrm{SAT}}
\newcommand{\Src}{\mathrm{Src}}
\newcommand{\Prim}{\mathrm{Prim}}
\newcommand{\one}{\mathbf{1}}
\begin{document}
\begin{center}
{\LARGE\bfseries The Odd Mesh Theorem\par}
\smallskip
{\large\bfseries (Verified in Lean)\par}
\medskip
{\large The discriminant of the lattice of lines of every Fermat surface of odd degree\par}
\bigskip
{\large Rafael Amichis Luengo\par}
\smallskip
{\small Madrid, Spain $\cdot$ tretoef@gmail.com $\cdot$ ORCID 0009-0008-6252-675X $\cdot$ version 3, 18 December 2026 (versions 1 and 2: same day)\par}
\end{center}

\begin{abstract}
For $m\ge3$ the complex Fermat surface $S_m=\{x_0^m+x_1^m+x_2^m+x_3^m=0\}\subset\Pp^3$ contains exactly $3m^2$ lines. Let $V_m$ be the lattice spanned by their classes in $H^2(S_m,\Z)$, with the intersection form. We prove that for every odd $m\ge3$
\[
\det V_m \;=\; m^{3(m-3)^2}.
\]
This was observed by computer by Sch\"utt, Shioda and van Luijk for odd $m\le81$, proved for prime $m\ge5$ in the Watermark Theorem, and proved for every odd prime power $m\ge7$, with the discriminant group, in our Vibrated Watermark Theorem. The new case is every odd $m$ with two or more distinct prime factors (for example $m=15,21,35,45$); we also give a second, independent proof for prime powers. Since the lines generate $\NS(S_m)$ when $\gcd(m,6)=1$ (Degtyarev), it gives $|\disc\NS(S_m)|=m^{3(m-3)^2}$ for every $m$ prime to $6$, the value Shioda expected. The proof has three parts. (1) Splitting by the characters of the part of the symmetry group of order prime to $p$ reduces the $p$-part of the discriminant to the case where $m=p^e$ is a prime power, and shows that primes not dividing $m$ do not occur. (2) For $m=p^e$ the pencils of lines of $(\Z/p^e)^2$, at every level $p^f$, $1\le f\le e$, and the functions that sum to zero on every coset of $p^{f-1}\Z/p^f$, give an orthogonal sublattice of known index; the discriminant becomes a closed formula plus twice the index of an explicit sublattice of the kernel. (3) That index is read off from the relations among the functions that build the kernel, now modulo $p^e$ and, when $p=3$, modulo $3p^e$, where a wrap-around condition moves a factor $3$ between two summands of the quotient. The reduction in (1) is what is new for composite degrees; (2) and (3) are a second proof, by a different route, of the prime-power case of the Vibrated Watermark Theorem. Every step was checked by machine on several degrees and read by independent readers. The equality $|\det V_m|=m^{3(m-3)^2}$ for every odd $m$, for the explicit matrix $G_m$, is checked in Lean~4 with Mathlib, with no hypothesis and no citation inside Lean; the Lean proof of the reduction takes a different route (kernel counts, no roots of unity), and the prime-power case is taken in Lean from the Vibrated Watermark certificate.
\end{abstract}

\section{Introduction}

Let $S_m\subset\Pp^3(\C)$ be the Fermat surface $x_0^m+x_1^m+x_2^m+x_3^m=0$. For $m\ge3$ it contains exactly $3m^2$ lines, and the lattice they span in $\NS(S_m)$ has been studied since Shioda's work on Fermat varieties \cite{Sh79,Sh82,AS83,Sh87}. Their classes span $\NS(S_m)\otimes\Q$ if and only if $m\le4$ or $\gcd(m,6)=1$ \cite{Sh82} (see \cite[\S3]{SSvL}), and in that case they span $\NS(S_m)$ over $\Z$ \cite{SSvL,Deg}. At the end of \cite{Sh87} (\S7) Shioda asked whether $|\det\NS(S_p)|=p^{3(p-3)^2}$ for prime $p$. Sch\"utt, Shioda and van Luijk computed the determinant of the intersection form on their basis of lines for every odd $m\le81$ and found $m^{3(m-3)^2}$ \cite[end of \S4]{SSvL}; Shioda used this value as expected for every $m$ prime to $6$ in \cite[\S6.5, Conjecture~23]{Sh15}. Aljovin, Movasati and Villaflor computed the elementary divisors for $m\le14$ \cite[Table~1]{AMV}. For prime $m=p\ge5$ the formula was proved in \cite{WM9} (the Watermark Theorem), and for every odd prime power $m=p^e\ge7$, together with the discriminant group, in \cite[Corollary~4]{VWM} (the Vibrated Watermark Theorem), both with certificates in Lean. In this paper we prove it for every odd degree: the new case is $m$ with at least two distinct prime factors.

\begin{theorem}[The Odd Mesh Theorem]\label{thm:main}
For every odd $m\ge3$, the lattice $V_m$ spanned by the classes of the $3m^2$ lines of $S_m$ in $H^2(S_m,\Z)$, with the intersection form, is free of rank $3(m-1)(m-2)+1$, and the Gram matrix of every $\Z$-basis of $V_m$ has determinant
\[
\det V_m=m^{3(m-3)^2}.
\]
\end{theorem}

\begin{corollary}\label{cor:NS}
For every $m\ge5$ with $\gcd(m,6)=1$, $|\disc\NS(S_m)|=m^{3(m-3)^2}$, and the transcendental lattice $T_m=\NS(S_m)^\perp\subset H^2(S_m,\Z)$, of rank $(m-1)(m-3)^2$, has $|\disc T_m|=m^{3(m-3)^2}$.
\end{corollary}

\begin{proof}
For $\gcd(m,6)=1$ the lines generate $\NS(S_m)$ \cite[Theorem~1.2]{Deg}, so $\NS(S_m)=V_m$. The rest is the argument of \cite[\S1, the corollary on $T_p$]{WM9}: $H^2(S_m,\Z)$ is unimodular, $\NS(S_m)$ is primitive in it, so the discriminant groups of $\NS(S_m)$ and $T_m$ are isomorphic; and $b_2(S_m)-\rho=(m^3-4m^2+6m-2)-(3m^2-9m+7)=(m-1)(m-3)^2$.
\end{proof}

When $3\mid m$ the lines do not span $\NS(S_m)\otimes\Q$, and Theorem~\ref{thm:main} is a statement about the lattice of the lines alone; by Degtyarev \cite[Theorem~1.3]{Deg} that lattice is primitive in $\NS(S_m)$ for every $m$. Even degrees are not treated here (\S\ref{sec:history}).

\paragraph{The proof.} Everything is proved for an explicit integer matrix $G_m$ of size $3m^2$ (\S\ref{sec:config}), which is the intersection matrix of the lines (Proposition~\ref{prop:geom}); $V_m=A/\ker G_m$ with $A=\Z^{3m^2}$, so $|\det V_m|$ is the product of the non-zero elementary divisors of $G_m$. Fix a prime $p$ and write $m=kq$ with $q=p^e$ and $p\nmid k$.
\begin{itemize}
\item \emph{Reduction} (\S\ref{sec:reduction}). Over the unramified ring $\Z_p[\zeta_k]$ the group $(\Z/k)^4/\Z/k$ acts on the lines with order prime to $p$, and $G_m$ splits into pieces indexed by its characters. There are four types of pieces, and only the trivial character sees the configuration of degree $q$; its piece is $k^3G_q$. This gives
\[
v_p(\det V_m)-3(m-3)^2e\;=\;v_p(\det V_q)-3(q-3)^2e
\]
(Theorem~\ref{thm:R}), and, for $e=0$, $v_p(\det V_m)=0$: primes not dividing $m$ do not occur.
\item \emph{The core} (\S\S\ref{sec:pencils}--\ref{sec:core}). For $q=p^e$ we extend the integral route of \cite{WM9} from $\F_p$ to $\Z/q$. The kernel $K=\ker G_q$ contains the explicit sublattice $\SAT$ of \cite{WM9}, and $K/\SAT$ is the kernel of the reduction of the map that builds $\SAT$, modulo $q$ when $p\ge5$ and modulo $3q$ when $p=3$; it has order $q^{12}$ in both cases (Theorem~\ref{thm:KSAT}). The pencils of every level $p^f$, applied to the \emph{primitive} functions of level $f$ (those that sum to zero on every coset of $p^{f-1}\Z/p^f$), give an orthogonal sublattice $F$ with an explicit Gram matrix, and the index of its image in $V_q$ is computed through $K/\SAT$ and a recursion for the primitive functions (Theorem~\ref{thm:index}). The result is $v_p(\det V_q)=3(q-3)^2e$.
\end{itemize}
Together these prove Theorem~\ref{thm:main} (\S\ref{sec:proof}). The prime-power case $v_p(\det V_q)=3(q-3)^2e$ is \cite[Corollary~4]{VWM} for $q\ge7$, proved there by twelve shadow maps, a binomial-moment lemma and the identity $GYG=6q^2G$; the proof in \S\S\ref{sec:pencils}--\ref{sec:core} is a second, independent one, closer to the integral route of \cite{WM9}, and it gives in addition the structure of $K/\SAT$. A reader who accepts \cite{VWM} needs only \S\ref{sec:reduction} for Theorem~\ref{thm:main}.

\paragraph{The name.} The determinant of a lattice is the volume of its fundamental domain: it measures how fine the mesh is that the lines weave in the cohomology of the surface. The Watermark Theorem \cite{WM9} read this mesh in prime degree and the Vibrated Watermark Theorem \cite{VWM} in odd prime-power degree; here it is read in every odd degree. At $p=3$ the twelve factors of $K/\SAT$ are not all of size $q$: one shrinks to $q/3$ and one grows to $3q$ (Theorem~\ref{thm:KSAT}), and the order is unchanged.

\paragraph{Notation.} For a ring $R$ and a finite abelian group $X$, functions $u:X\to R$ are added pointwise; $\Sigma u=\sum_{x\in X}u(x)$. For a prime $p$, $v_p$ is the $p$-adic valuation. For $u:\Z/n\to R$ put $u^{\pm}(x)=u(x\pm1)$ and $\Delta u=u^+-u$. $\delta_c$ is the indicator of the point $c$.

\section{The configuration and the lattice}\label{sec:config}

Let $m\ge3$ be odd, $P_m=(\Z/m)^2$ with elements $(k,l)$, and $I_m=\{0,1,2\}\times P_m$; the first coordinate is the \emph{family}. Let $A=\Z^{I_m}$ and let $G=G_m\in\Z^{I_m\times I_m}$ be the symmetric matrix with the following entries, for lines $\ell=(j,k,l)$ and $\ell'=(j',k',l')$ (all equalities in $\Z/m$):
\begin{itemize}
\item same family: $G_{\ell\ell}=2-m$; for $(k,l)\ne(k',l')$, $G_{\ell\ell'}=1$ if $k=k'$ or $l=l'$, else $0$;
\item families $0,1$: $G_{\ell\ell'}=1$ if $k-l=k'-l'$; families $1,2$: $1$ if $k+l=k'+l'$; families $0,2$ ($j=0$, $j'=2$): $1$ if $k'-l'=k+l+1$; else $0$;
\item the remaining entries by symmetry.
\end{itemize}
This is the matrix of \cite[\S2]{WM9} with $\Z/m$ in place of $\F_p$. Let $K=\ker G$, $V=A/K$ with the form induced by $B(x,y)=x^{\mathsf T}Gy$. $V$ is free, and $K$ is saturated in $A$. For $j\in\{0,1,2\}$ let $N_j\in A$ be the indicator of family $j$ and $\one=N_0+N_1+N_2$; for $x\in A$, $x_j:P_m\to\Z$ is its restriction to family $j$ and $\aug(x_j)=\Sigma x_j$. Each row of $G$ has, in each other family, the value $1$ exactly on an \emph{incidence set}, which is a \emph{$-$ set} $\{k'-l'=c\}$ or a \emph{$+$ set} $\{k'+l'=c\}$ of $m$ points; the table is that of \cite[\S2]{WM9}. As there, $GN_j=m\one$ and $G\one=3m\one$.

\begin{lemma}\label{lem:edisc}
$|\det V|$ is the product of the non-zero elementary divisors of $G$, and for every prime $\ell$, $v_\ell(\det V)$ is the sum of the valuations of the non-zero elementary divisors of $G$ over $\Z_\ell$, or over any finite unramified extension of $\Z_\ell$.
\end{lemma}

\begin{proof}
$K$ is saturated, so $A=K\oplus C$ for some $C$, and in an adapted basis $G=\operatorname{diag}(0,G_C)$, where $G_C$ is the Gram matrix of a basis of $V$. Elementary divisors do not change under an unramified extension of $\Z_\ell$, which is faithfully flat.
\end{proof}

\begin{proposition}\label{prop:geom}
Put $\eta=e^{\pi i/m}$, $\zeta=\eta^2$. For $(a,b)\in P_m$ the lines
\[
\begin{array}{lll}
\text{family }0: & x_0=\eta\zeta^ax_1, & x_2=\eta\zeta^bx_3;\\
\text{family }1: & x_0=\eta\zeta^ax_2, & x_1=\eta\zeta^bx_3;\\
\text{family }2: & x_0=\eta\zeta^ax_3, & x_1=\eta\zeta^bx_2
\end{array}
\]
are the $3m^2$ lines of $S_m$, and their intersection matrix is $G_m$. The lattice spanned by their classes in $H^2(S_m,\Z)$ is isometric to $V_m$.
\end{proposition}

\begin{proof}
The first two statements are \cite[\S3]{WM9}, whose proof uses only $\eta^m=-1$ and is valid for every $m\ge3$ (the lines are those of \cite{SSvL}). For the last, a class $x$ in the span $\Lambda$ of the lines that pairs to zero with every line pairs to zero with the class $h$ of a plane section ($h$ is the sum of the $m$ lines of family $0$ with a fixed $a$, cut by the plane $x_0=\eta\zeta^ax_1$) and with itself; by the Hodge index theorem $x=0$ in $\NS(S_m)\otimes\mathbb R$, and $\NS(S_m)\subseteq H^2(S_m,\Z)$ is torsion free ($S_m$ is simply connected). So $x\in A$ has class $0$ if and only if $Gx=0$, and $\Lambda\cong A/K$.
\end{proof}

\section{The reduction to prime powers}\label{sec:reduction}

Fix a prime $p$ and write $m=kq$, $q=p^e$ ($e\ge0$), $p\nmid k$. By the Chinese remainder theorem $\Z/m=\Z/q\times\Z/k$, and we write a coordinate $A\in\Z/m$ as $(a,x)$. For $e=0$ the matrix $G_1$ (three lines, all incidences true) is the all-ones matrix $J_3$, whose only non-zero elementary divisor is $1$.

\paragraph{The symmetry.} For $g=(g_0,g_1,g_2,g_3)\in(\Z/k)^4$ let $g$ act on the lines by translating the $\Z/k$-parts of the coordinates: by $(g_0-g_1,g_2-g_3)$ on family $0$, $(g_0-g_2,g_1-g_3)$ on family $1$, $(g_0-g_3,g_1-g_2)$ on family $2$. $G$ is invariant: same-family entries depend on equality of coordinates; for families $0,1$ both sides of $k-l=k'-l'$ shift by $g_0-g_1-g_2+g_3$; for $1,2$ both sides of $k+l=k'+l'$ shift by $g_0+g_1-g_2-g_3$; for $0,2$ both $k'-l'$ and $k+l$ shift by $g_0-g_1+g_2-g_3$. The diagonal acts trivially, so $H=(\Z/k)^4/\Z/k$, of order $k^3$, acts.

Let $W$ be the ring generated over $\Z_p$ by a primitive $k$-th root of unity $\zeta_k$ in $\overline{\Q}_p$: an unramified discrete valuation ring in which $k$ is a unit. A character of $H$ is $\psi=(c_0,c_1,c_2,c_3)\in(\Z/k)^4$ with $\sum c_i=0$, $\psi(g)=\zeta_k^{\sum c_ig_i}$. On family $j$, for $(\alpha,\beta)\in(\Z/k)^2$ and $(a,b)\in(\Z/q)^2$, the vector $L^{(j)}_{\alpha\beta}(a,b)=\sum_{x,y\in\Z/k}\zeta_k^{\alpha x+\beta y}\,e_{(j,(a,x),(b,y))}$ is an $H$-eigenvector (precisely, $g\cdot L=\psi(g)^{-1}L$; the labelling is inverted uniformly in the three families, which changes nothing below) with character
\[
\psi=(\alpha,-\alpha,\beta,-\beta)\ (j=0),\qquad(\alpha,\beta,-\alpha,-\beta)\ (j=1),\qquad(\alpha,\beta,-\beta,-\alpha)\ (j=2).
\]
Since the character table of $(\Z/k)^2$ has determinant a unit of $W$, all these vectors together form a $W$-basis of $A\otimes W$. Let $A_\psi$ be the span of those with character $\psi$. Since $B$ is $H$-invariant, $B(A_\psi,A_{\psi'})=0$ unless $\psi'=\bar\psi:=\psi^{-1}$; as $k$ is odd, $\psi=\bar\psi$ only for $\psi=1$. Let $M_\psi$ be the matrix of $B$ between the basis $L_{\alpha\beta}$ of $A_\psi$ and the basis $L_{-\alpha,-\beta}$ of $A_{\bar\psi}$ (in the same order of families and of $(a,b)$). Then $M_{\bar\psi}=M_\psi^{\mathsf T}$, and $G$ is block diagonal with blocks $\begin{pmatrix}0&M_\psi\\M_\psi^{\mathsf T}&0\end{pmatrix}$ for the pairs $\{\psi,\bar\psi\}$ and $M_1$. So by Lemma~\ref{lem:edisc}
\begin{equation}\label{eq:sumpsi}
v_p(\det V_m)=\sum_\psi d(M_\psi),\qquad d(M):=\textstyle\sum v_p(\text{non-zero elementary divisors of }M\text{ over }W).
\end{equation}

\begin{lemma}\label{lem:pdet}
Let $M\in W^{n\times n}$ be symmetric of rank $r$, and let $R=\ker M\cap W^n$; let $R$ also denote a matrix whose columns are a basis of $R$, and assume $\det R^{\mathsf T}R\neq0$. Then $d(M)=v_p(e_r(M))-v_p(\det R^{\mathsf T}R)$, where $e_r(M)$ is the sum of the principal $r\times r$ minors of $M$; if $M$ is diagonalizable, $e_r(M)$ is the product of its non-zero eigenvalues.
\end{lemma}

\begin{proof}
$R$ is saturated, so there is $U\in GL_n(W)$ whose first $n-r$ columns are a basis of $R$, and $U^{\mathsf T}MU=\operatorname{diag}(0,N)$ with $N$ non-singular; $d(M)=v_p(\det N)$. Write $U^{-1}=\binom{Y}{X}$ with $X$ of size $r\times n$; then $M=X^{\mathsf T}NX$, and by the Cauchy--Binet formula, twice, $e_r(M)=\det N\cdot\det(XX^{\mathsf T})$. The rows of $X$ are a basis of the saturated module $R^\perp=\{y:y^{\mathsf T}R=0\}$, and in the unimodular lattice $W^n$ a saturated submodule and its orthogonal complement have discriminants of equal valuation when the submodule is non-degenerate (cf.\ \cite[Prop.~1.6.1]{Nik}; the proof there, written for lattices over $\Z$, works verbatim over the principal ideal domain $W$ and does not use evenness).
\end{proof}

\begin{proposition}\label{prop:types}
Let $\psi$ correspond to $(\alpha,\beta)$ on family $j$.
\begin{enumerate}[label=(\roman*)]
\item If $\alpha,\beta\ne0$ and $\psi$ occurs in no other family, $M_\psi=-mk^2I_{q^2}$ and $d(M_\psi)=q^2e$.
\item If exactly one of $\alpha,\beta$ is $0$, $M_\psi$ is the direct sum of $q$ blocks $k^2(kJ_q-mI_q)$, one for each value of the $\Z/q$-part of the coordinate whose character is non-trivial, and $d(M_\psi)=q(q-2)e$.
\item If $\psi=1$, $M_1=k^3G_q$, and $d(M_1)=v_p(\det V_q)$.
\item If $\psi$ occurs in two families, $d(M_\psi)=2q(q-1)e$.
\end{enumerate}
No $\psi\neq1$ occurs in three families. For each family there are $(k-1)(k-3)$ characters of type (i) and $2(k-1)$ of type (ii); there are $3(k-1)$ characters of type (iv) (one for each pair of families and each $\alpha\neq0$) and one of type (iii).
\end{proposition}

\begin{proof}
On one family $G$ is $[A=A']+[B=B']-m[A=A'][B=B']$ on lines with coordinates $(A,B)$. Summing over the $\Z/k$-parts with the weights $\zeta_k^{\alpha(x-x')+\beta(y-y')}$ gives
\[
B\big(L_{\alpha\beta}(a,b),L_{-\alpha,-\beta}(a',b')\big)=k^3\big([\beta=0][a=a']+[\alpha=0][b=b']\big)-mk^2[a=a'][b=b'].
\]
(i) follows. In (ii), say $\beta=0$: the matrix is $k^2[a=a'](kJ-mI)$ in $(b,b')$; $kJ_q-mI_q$ is symmetric with eigenvalue $kq-m=0$ on $\one$ and $-m$ on $\one^\perp$, its kernel is $W\one$ with $\one^{\mathsf T}\one=q$, and Lemma~\ref{lem:pdet} gives $(q-1)e-e$ per block. (iii): every incidence condition splits by the Chinese remainder theorem into the same condition modulo $q$ and modulo $k$ (the $+1$ of the $0,2$ incidence becomes $+1$ in both), and for fixed $\Z/q$-parts the number of $(x,y,x',y')\in(\Z/k)^4$ satisfying the $\Z/k$-part of an incidence is $k^3$ (for the same family, $[A=A']$ contributes $k\cdot k^2$); so $M_1=k^3G_q$, whose elementary divisors are those of $G_q$ times a unit.

Which characters occur in two families: comparing the three forms, families $0$ and $1$ share $(\alpha,-\alpha,-\alpha,\alpha)$, families $1$ and $2$ share $(\alpha,\alpha,-\alpha,-\alpha)$, families $0$ and $2$ share $(\alpha,-\alpha,\alpha,-\alpha)$; all three share a character only if $2\alpha=0$, i.e.\ $\alpha=0$. In each case both coordinate characters are non-trivial in both families ($\beta=\pm\alpha$ in family $0$), which gives the counts.

(iv) Take families $0,1$ and $\psi=(\alpha,-\alpha,-\alpha,\alpha)$, $\alpha\ne0$. The diagonal blocks are $-mk^2I_{q^2}$ by (i). The incidence $A-B=A'-B'$ splits into $a-b=a'-b'$ and $x-y=x'-y'$, and on the latter the weight is $1$; so both cross blocks are $k^3C$ with $C=\Phi\Phi^{\mathsf T}$, where $\Phi$ is the $q^2\times q$ matrix of the fibres of $(a,b)\mapsto a-b$. For the pair $1,2$ the same holds with $a+b$. For the pair $0,2$ the fibres are those of $a+b$ on family $0$ and of $a-b$ on family $2$, matched with the shift $+1$, and the cross blocks carry roots of unity: $B(L^{(0)}_\psi,L^{(2)}_{\bar\psi})$ has the factor $\zeta_k^{-\alpha}$ and $B(L^{(2)}_\psi,L^{(0)}_{\bar\psi})$ the factor $\zeta_k^{\alpha}$; multiplying the family-$2$ rows by $\zeta_k^{-\alpha}$ and the family-$2$ columns by $\zeta_k^{\alpha}$ (units) removes them and keeps the diagonal blocks. In all cases, up to such unit rescalings,
\[
M_\psi\sim k^2\begin{pmatrix}-mI&kC\\kC^{\mathsf T}&-mI\end{pmatrix},\qquad C=\Phi\Phi'^{\mathsf T},\quad \Phi^{\mathsf T}\Phi=\Phi'^{\mathsf T}\Phi'=qI_q,
\]
a symmetric matrix. On the vectors $(y,z)$ with $\Phi^{\mathsf T}y=0$, $\Phi'^{\mathsf T}z=0$ (dimension $2(q^2-q)$) it is $-mk^2$. On the vectors $(\Phi f,\Phi'g)$, since $kq=m$, it acts by $mk^2\begin{pmatrix}-1&1\\1&-1\end{pmatrix}$: eigenvalue $0$ on $f=g$ and $-2mk^2$ on $f=-g$, $q$ times each. So it is diagonalizable, $v_p(e_r)=2(q^2-q)e+q(e+v_p(2))$, the kernel $R=\{(\Phi f,\Phi'f)\}$ is saturated (the values of $f$ are entries of $\Phi f$), and $R^{\mathsf T}R=2qI_q$ has valuation $q(e+v_p(2))$. Lemma~\ref{lem:pdet} gives $d(M_\psi)=2(q^2-q)e$.
\end{proof}

\begin{theorem}[Reduction]\label{thm:R}
For odd $m=kq$, $q=p^e$, $p\nmid k$:
\[
v_p(\det V_m)-3(m-3)^2e=v_p(\det V_q)-3(q-3)^2e .
\]
In particular ($e=0$) $v_\ell(\det V_m)=0$ for every prime $\ell\nmid m$.
\end{theorem}

\begin{proof}
By \eqref{eq:sumpsi} and Proposition~\ref{prop:types},
$v_p(\det V_m)=3(k-1)(k-3)q^2e+6(k-1)q(q-2)e+6(k-1)q(q-1)e+v_p(\det V_q)$, and
$3(kq-3)^2-3(k-1)(k-3)q^2-6(k-1)q(q-2)-6(k-1)q(q-1)=3(q-3)^2$ identically. For $e=0$, $\det V_1=1$.
\end{proof}

\begin{corollary}\label{cor:rank}
$\operatorname{rank}G_m=3(m-1)(m-2)+1$ for every odd $m\ge3$; hence $\operatorname{rank}K=9m-7$.
\end{corollary}

\begin{proof}
Apply the decomposition with a prime $p\nmid m$ ($e=0$, $k=m$): the blocks of type (i) are non-zero scalars ($3(m-1)(m-3)$ of rank $1$), those of type (ii) are $0$, the $3(m-1)$ blocks of type (iv) have rank $1$, and $M_1=m^3J_3$ has rank $1$.
\end{proof}

So Theorem~\ref{thm:main} is equivalent to $v_p(\det V_q)=3(q-3)^2e$ for every odd prime power $q=p^e$. For $e=1$ and $p\ge5$ this is \cite[Theorem~1]{WM9}, for every odd prime power $q\ge7$ it is \cite[Corollary~4]{VWM}, and $\det V_3=1$ \cite{SSvL}. The proof below is a second, independent proof of these, for every odd $q=p^e$, $e\ge1$. The case $e=0$ of Theorem~\ref{thm:R} also gives, with no appeal to \cite[Corollary~3.2]{SSvL}, that no prime outside $q$ divides $\det V_q$.

\section{Pencils over \texorpdfstring{$\Z/q$}{Z/q}}\label{sec:pencils}

From now on $q=p^e$ with $p$ odd and $e\ge1$, $P=(\Z/q)^2$, $G=G_q$, $K=\ker G$, $A=\Z^{\{0,1,2\}\times P}$.

\paragraph{Pencils of level $f$.} For $1\le f\le e$, a \emph{pencil of level $f$} is one of the $p^f+p^{f-1}$ surjective homomorphisms $P\to\Z/p^f$
\[
\pi_t(k,l)=k+tl\ \ (t\in\Z/p^f),\qquad \pi^s(k,l)=sk+l\ \ (s\in p\Z/p^f),
\]
(one representative of each surjective linear form up to units). The \emph{axis} pencils are $\pi_0$ and $\pi_\infty:=\pi^0$; the \emph{overlap} pencils are $\pi_1$ and $\pi_{-1}$; the others are \emph{ordinary}. Reduction modulo $p^f$ maps the pencils of level $f'\ge f$ onto those of level $f$ (with $t\mapsto t\bmod p^f$, $s\mapsto s\bmod p^f$). For a family $j$, a pencil $\pi$ of level $f$ and $u:\Z/p^f\to\Z$, the \emph{pullback} $\pb_j^\pi(u)\in A$ is $u\circ\pi$ on family $j$ and $0$ elsewhere; for $y:P\to\Z$, $\fib_\pi(y)(c)=\sum_{\pi(z)=c}y(z)$.

\paragraph{Primitive functions.} $\Prim_f$ is the group of $u:\Z/p^f\to\Z$ whose sum over every coset of $p^{f-1}\Z/p^f$ vanishes. It is the orthogonal direct sum, over the $p^{f-1}$ cosets, of the sum-zero functions on a coset of $p$ points, so it is free of rank $\varphi(p^f)$ and its Gram determinant for $\langle u,v\rangle=\sum u(x)v(x)$ is $p^{p^{f-1}}$. A primitive function sums to zero over every coset of every non-zero subgroup of $\Z/p^f$ (each contains $p^{f-1}\Z/p^f$). Pulling back along the reduction $\Z/q\to\Z/p^f$ embeds $\Prim_f$ in $\Z^{\Z/q}$, and
\begin{equation}\label{eq:Qdec}
\Q^{\Z/q}=\Q\one\oplus\textstyle\bigoplus_{f=1}^e\Prim_f\otimes\Q
\end{equation}
orthogonally (ranks $1+\sum_f\varphi(p^f)=q$).

\begin{lemma}\label{lem:orth}
Let $\pi,\pi'$ be pencils of levels $f\le f'$, $(f,\pi)\neq(f',\pi')$, $u\in\Prim_f$, $v\in\Prim_{f'}$. Then $\sum_{z\in P}u(\pi z)v(\pi'z)=0$, while $\sum_zu(\pi z)u'(\pi z)=\frac{q^2}{p^f}\sum_xu(x)u'(x)$ and $\sum_zu(\pi z)=0$.
\end{lemma}

\begin{proof}
The image $H$ of $z\mapsto(\pi z,\pi'z)$ is a subgroup of $\Z/p^f\times\Z/p^{f'}$ and each of its elements has $q^2/|H|$ preimages. For fixed $b$, $\{a:(a,b)\in H\}$ is a coset of $\pi(\ker\pi')$, and for fixed $a$, $\{b:(a,b)\in H\}$ is a coset of $\pi'(\ker\pi)$. If $\pi(\ker\pi')\ne0$, the sum over $a$ of $u$ vanishes. Otherwise $\ker\pi'\subseteq\ker\pi$, so $\pi$ factors through $\pi'$ and, both being surjective, $\pi$ is the reduction of $\pi'$ modulo $p^f$; as $(f,\pi)\ne(f',\pi')$, $f<f'$, and $\pi'(\ker\pi)\supseteq\pi'(\ker(\bmod p^f\circ\pi'))=p^f\Z/p^{f'}\ne0$, so the sum over $b$ of $v$ vanishes. The other two statements hold because $\pi$ is surjective with fibres of $q^2/p^f$ points.
\end{proof}

\begin{lemma}[$G$ on pullbacks]\label{lem:G}
Let $\pi$ be a pencil of level $f$ and $u:\Z/p^f\to\Z$, and assume either $u\in\Prim_f$, or $f=e$, $\pi$ is an axis or overlap pencil and $\Sigma u=0$. Then:
\begin{enumerate}[label=(\alph*)]
\item axis: $G\,\pb_j^{\pi_0}(u)=G\,\pb_j^{\pi_\infty}(u)=0$;
\item ordinary ($u\in\Prim_f$): $G\,\pb_j^\pi(u)=-q\,\pb_j^\pi(u)$;
\item overlap: the six formulas of \cite[\S4, Lemma ``$G$ on pullbacks'', (c)]{WM9} with $q$ in place of $p$ and the shifts $u^\pm$ taken on $\Z/p^f$; for instance $G\,\pb_0^{\pi_{-1}}(u)=-q\,\pb_0^{\pi_{-1}}(u)+q\,\pb_1^{\pi_{-1}}(u)$ and $G\,\pb_0^{\pi_1}(u)=-q\,\pb_0^{\pi_1}(u)+q\,\pb_2^{\pi_{-1}}(u^-)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\ell=(j,k,l)$. The entry of $G\pb_j^\pi(u)$ at $\ell$ is $(2-q)u(\pi(k,l))+\sum_{l'\ne l}u(\pi(k,l'))+\sum_{k'\ne k}u(\pi(k',l))$. As $l'$ runs over $\Z/q$, $\pi(k,l')$ runs uniformly over a coset of the subgroup generated by $\pi(0,1)$ ($t$ for $\pi_t$, $1$ for $\pi^s$); it is $0$ only for $\pi_0$. Likewise $\pi(k',l)$ runs over a coset of the subgroup generated by $\pi(1,0)$ ($1$, resp.\ $s$), which is $0$ only for $\pi_\infty$. Under either hypothesis $u$ sums to zero over the non-zero ones (under the second, these subgroups are $0$ or all of $\Z/q$). So the entry is $(2-q)u+(q-1)u-u=0$ for an axis pencil and $(2-q)u-u-u=-qu$ otherwise. At a line of another family the entry is the sum of $u\circ\pi$ over an incidence set. On a $-$ set $\{k'-l'=c\}$, $\pi_t=c+(1+t)l'$ and $\pi^s=sc+(1+s)l'$; on a $+$ set $\{k'+l'=c\}$, $\pi_t=tc+(1-t)k'$ and $\pi^s=c+(s-1)k'$. These run uniformly over cosets of non-zero subgroups, so the sum vanishes, except for $\pi_{-1}$ on a $-$ set and $\pi_1$ on a $+$ set, where $\pi$ is constant and the entry is $q\,u(\text{value})$. Reading the values off the incidence table gives the formulas, exactly as in \cite[\S4]{WM9}.
\end{proof}

\section{The kernel}\label{sec:kernel}

\begin{definition}
Let $R$ be a commutative ring. A \emph{datum} over $R$ consists of functions $a_j,b_j,w_i:\Z/q\to R$ ($i,j\in\{0,1,2\}$) and $\varepsilon_1,\varepsilon_2\in R$; it is \emph{admissible} if the nine functions have sum zero in $R$. The admissible data form $\Src_R$. The map $s_R:\Src_R\to R^{\{0,1,2\}\times P}$ is
\[
\begin{array}{ll}
(0,k,l)\mapsto a_0(k)+b_0(l)+w_0(k-l)+w_2(k+l)+\varepsilon_1,\\
(1,k,l)\mapsto a_1(k)+b_1(l)+w_0(k-l)+w_1(k+l)+\varepsilon_2-\varepsilon_1,\\
(2,k,l)\mapsto a_2(k)+b_2(l)+w_1(k+l)+w_2(k-l-1)-\varepsilon_2,
\end{array}
\]
and $\SAT=s_\Z(\Src_\Z)$. In pullbacks (level $e$), $s_\Z$ of a datum is $\sum_j(\pb_j^{\pi_0}(a_j)+\pb_j^{\pi_\infty}(b_j))+(\pb_0^{\pi_{-1}}+\pb_1^{\pi_{-1}})(w_0)+(\pb_1^{\pi_1}+\pb_2^{\pi_1})(w_1)+\pb_0^{\pi_1}(w_2)+\pb_2^{\pi_{-1}}(w_2^-)+\varepsilon_1(N_0-N_1)+\varepsilon_2(N_1-N_2)$.
\end{definition}

As in \cite[\S5]{WM9}, Lemma~\ref{lem:G}(a),(c) at level $e$ give $\SAT\subseteq K$. Reduction maps $\Src_\Z$ onto $\Src_{\Z/n}$ for every $n$ (lift a function and correct it at $0$ by its sum), and $s_{\Z/n}(\theta\bmod n)=s_\Z(\theta)\bmod n$.

\begin{lemma}[Relations]\label{lem:C}
Let $q=p^e$, $p$ odd.
\begin{enumerate}[label=(\alph*)]
\item $s_\Q$ is injective; hence $\operatorname{rank}\SAT=9q-7=\operatorname{rank}K$ and $K\otimes\Q=\SAT\otimes\Q$.
\item If $p\ge5$, $\ker s_{\Z/q}\cong(\Z/q)^{12}$.
\item If $p=3$, $\ker s_{\Z/3q}\cong\Z/(q/3)\oplus(\Z/q)^{10}\oplus\Z/(3q)$; its order is $q^{12}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $R\in\{\Q,\Z/q,\Z/3q\}$ and let $\theta$ be a datum over $R$ (not yet assumed admissible) with $s_R(\theta)=0$. Write the three identities as $a_j(k)+b_j(l)=-W_j(k,l)-E_j$ with $W_0=w_0(k-l)+w_2(k+l)$, $W_1=w_0(k-l)+w_1(k+l)$, $W_2=w_1(k+l)+w_2(k-l-1)$, $E_0=\varepsilon_1$, $E_1=\varepsilon_2-\varepsilon_1$, $E_2=-\varepsilon_2$. With $\square$ and $\Delta^2$ as in \cite[\S5, Lemma ``Relations modulo $p$'']{WM9}, $\square[w(k-l)]=-(\Delta^2w)(k-l-1)$ and $\square[w(k+l)]=(\Delta^2w)(k+l)$, and $\square$ kills functions of $k$ alone and of $l$ alone. Since $q$ is odd, $(k,l)\mapsto(k+l,k-l)$ is a bijection of $P$, and as in \cite{WM9} we get $\Delta^2w_0=\Delta^2w_1=\Delta^2w_2=2c$ for one $c\in R$ ($2$ is a unit in $R$).

\emph{The functions $w$.} Let $w:\Z/q\to R$ with $\Delta^2w=2c$, and put $\beta=w(0)$, $\alpha=\Delta w(0)$. On the representatives $x=0,\dots,q-1$, induction gives $\Delta w(x)=\alpha+2cx$ and $w(x)=\beta+\alpha x+cx(x-1)$. Periodicity imposes two conditions: $\Delta^2w(q-1)=\Delta w(0)-\Delta w(q-1)=2c$, i.e.\ $2cq=0$; and $\sum_{x=0}^{q-1}\Delta w(x)=0$, i.e.\ $q\alpha+cq(q-1)=0$. Conversely $(\beta,\alpha,c)$ satisfying them defines such a $w$. Over $\Q$: $c=\alpha=0$. Over $\Z/q$: no condition. Over $\Z/3q$ (\emph{the wrap}): $2cq\equiv0\pmod{3q}$ forces $c\in3R$, and then $q\alpha\equiv0\pmod{3q}$ forces $\alpha\in3R$.

\emph{The functions $a,b$.} With all $\Delta^2w_i=2c$, $\square(W_j)=0$, and a function $\Phi$ on $P$ with $\square\Phi=0$ satisfies $\Phi(k,l)=\Phi(k,0)+\Phi(0,l)-\Phi(0,0)$. So, with $\Phi_j=-W_j-E_j$, the solutions are $a_j(k)=\Phi_j(k,0)-\Phi_j(0,0)+A_j$, $b_j(l)=\Phi_j(0,l)-A_j$, $A_j\in R$ free. Thus $\ker s_R$ (on all data) is parametrized injectively by $(c,\alpha_i,\beta_i,A_j,\varepsilon_1,\varepsilon_2)$ subject to the periodicity conditions; it remains to impose admissibility.

\emph{The sums.} $\Sigma w_i=q\beta_i+\alpha_iq(q-1)/2+c\,q(q-1)(q-2)/3$. In $\Sigma_lb_j(l)=-\Sigma_lW_j(0,l)-qE_j-qA_j$, each $W_j(0,\cdot)$ is a sum of two $w$'s composed with bijections of $\Z/q$, so $\Sigma_lW_j(0,l)$ is a sum of two $\Sigma w_i$; likewise $\Sigma_ka_j(k)=-\Sigma_kW_j(k,0)-qE_j+q(W_j(0,0)+E_j)+qA_j$.

(a) Over $\Q$, $w_i=\beta_i$, and $\Sigma w_i=q\beta_i=0$ gives $\beta_i=0$; then $\Sigma b_j=-q(E_j+A_j)=0$ and $\Sigma a_j=qA_j=0$ give $A_j=E_j=0$, so $\theta=0$. Hence $\operatorname{rank}\SAT=\operatorname{rank}\Src_\Z=9(q-1)+2$, which equals $\operatorname{rank}K=9q-7$ by Corollary~\ref{cor:rank}; with $\SAT\subseteq K$, $K\otimes\Q=\SAT\otimes\Q$.

(b) Over $\Z/q$ with $\gcd(q,6)=1$, $(q-1)/2\in\Z$ and $3\mid(q-1)(q-2)$, so every $\Sigma w_i\equiv0$, hence every $\Sigma a_j\equiv\Sigma b_j\equiv0$: all twelve parameters are free, and $\ker s_{\Z/q}\cong(\Z/q)^{12}$.

(c) Over $R=\Z/3q$, write $c=3\gamma$, $\alpha_i=3\alpha_i'$ with $\gamma,\alpha'_i\in\Z/q$. Then $\alpha_iq(q-1)/2\equiv0$ and, since $(q-1)(q-2)\equiv2\pmod3$, $c\,q(q-1)(q-2)/3\equiv2\gamma q$, so $\Sigma w_i\equiv q(\beta_i+2\gamma)$: \emph{$\Sigma w_i=0\iff\beta_i\equiv\gamma\pmod3$}. Given these, $\Sigma b_j\equiv-q(E_j+A_j)$: \emph{$A_j\equiv-E_j\pmod3$}. Given these, $\Sigma a_j\equiv q(W_j(0,0)-E_j)$: \emph{$W_j(0,0)\equiv E_j\pmod3$}, that is $\beta_0+\beta_2\equiv\varepsilon_1$, $\beta_0+\beta_1\equiv\varepsilon_2-\varepsilon_1$ and $\beta_1+w_2(q-1)\equiv-\varepsilon_2$, where $w_2(q-1)\equiv\beta_2\pmod3$ because $3\mid\alpha_2,c$. With $\beta_i\equiv\gamma$ these read $\varepsilon_1\equiv2\gamma$, $\varepsilon_2\equiv\gamma$, $\varepsilon_2\equiv\gamma$: the third follows from the first two. So admissibility is eight independent congruences modulo $3$, each solved for one of $\beta_0,\beta_1,\beta_2,A_0,A_1,A_2,\varepsilon_1,\varepsilon_2$ in terms of $\gamma$. The kernel is therefore $(\Z/q)^3$ (the $\alpha'_i$) times $(\Z/q)^7$ (each of the other seven pivot variables is a fixed combination of $\beta_0$ plus $3$ times a free element of $\Z/q$) times the group $\{(\gamma,\beta_0)\in\Z/q\times\Z/3q:\beta_0\equiv\gamma\pmod3\}$, of order $q^2$, which is generated by $(1,1)$, of order $3q$, and $(0,3)$, of order $q$, with $\langle(1,1)\rangle\cap\langle(0,3)\rangle$ of order $3$; it is $\Z/3q\oplus\Z/(q/3)$. Hence (c); the order is $q^{3}q^{7}q^{2}=q^{12}$.
\end{proof}

\begin{definition}
For $x\in A$ and a pencil $\pi$ of level $e$ put $f_{j,\pi}=\fib_\pi(x_j)$ and $\mu_j=\aug(x_j)/q$. The datum $\Theta(x)$ over $\Q$ is
\[
\begin{gathered}
a_j=f_{j,\pi_0}-\mu_j,\quad b_j=f_{j,\pi_\infty}-\mu_j,\\
w_0=f_{0,\pi_{-1}}-\mu_0,\quad w_1=f_{1,\pi_1}-\mu_1,\quad w_2=f_{0,\pi_1}-\mu_0,\quad \varepsilon_1=\mu_0,\quad \varepsilon_2=-\mu_2 .
\end{gathered}
\]
It is admissible, since $\Sigma f_{j,\pi}=\aug(x_j)=q\mu_j$.
\end{definition}

\begin{lemma}\label{lem:Theta}
$\Theta(s_\Q(\theta))=q\theta$ for every $\theta\in\Src_\Q$. Hence $s_\Z(\Theta(x))=qx$ for every $x\in K$.
\end{lemma}

\begin{proof}
Let $y=s_\Q(\theta)$. $\aug(y_0)=q^2\varepsilon_1$, $\aug(y_1)=q^2(\varepsilon_2-\varepsilon_1)$, $\aug(y_2)=-q^2\varepsilon_2$, so the $\varepsilon$-entries of $\Theta(y)$ are $q\varepsilon_1,q\varepsilon_2$. On a fibre of $\pi_0$ in family $0$ ($k$ fixed), $l$, $k-l$ and $k+l$ run over $\Z/q$, so $f_{0,\pi_0}(k)=qa_0(k)+q\varepsilon_1$; on a fibre of $\pi_{-1}$ ($k-l=d$ fixed), $k$, $l$ and $k+l=d+2l$ run over $\Z/q$, so $f_{0,\pi_{-1}}(d)=qw_0(d)+q\varepsilon_1$; the other entries are the same computation. Subtracting $\mu_j$ gives $q\theta$. For $x\in K$, Lemma~\ref{lem:C}(a) gives $x=s_\Q(\theta)$ with $\theta\in\Src_\Q$, so $s(\Theta(x))=s(q\theta)=qx$.
\end{proof}

\begin{lemma}[Augmentations on the kernel]\label{lem:aug}
For $x\in K$, with $s_j=\aug(x_j)$: $s_0+s_1+s_2=0$ and $q\mid3s_j$ for every $j$; if $p\ge5$, $q\mid s_j$.
\end{lemma}

\begin{proof}
$0=N_0^{\mathsf T}Gx=q\sum_\ell x(\ell)$. Let $y$ be the indicator of the fibre $\{\pi_1=c\}$ in family $0$; then $qy=\pb_0^{\pi_1}(q\delta_c-1)+N_0$, and Lemma~\ref{lem:G}(c) with $GN_0=q\one$ gives $Gy=2N_0+N_1+q\chi-qy$, with $\chi$ the indicator of a fibre of $\pi_{-1}$ in family $2$. Likewise, for the fibre $y'$ of $\pi_{-1}$ in family $0$, $Gy'=2N_0+N_2+q\chi'-qy'$. Pairing with $x\in K$: $2s_0+s_1\equiv2s_0+s_2\equiv0\pmod q$. With $s_0+s_1+s_2=0$ this gives $3s_0\equiv0$ and $s_1\equiv s_2\equiv-2s_0$, so $q\mid3s_j$. If $p\ge5$, $3$ is a unit modulo $q$.
\end{proof}

\begin{theorem}\label{thm:KSAT}
Let $q=p^e$, $p$ odd, and put $(n,\lambda)=(q,1)$ if $p\ge5$, $(n,\lambda)=(3q,3)$ if $p=3$. Then $x\mapsto\lambda\Theta(x)\bmod n$ is an isomorphism $K/\SAT\cong\ker s_{\Z/n}$. In particular $[K:\SAT]=q^{12}$; $K/\SAT\cong(\Z/q)^{12}$ for $p\ge5$, and $K/\SAT\cong\Z/(q/3)\oplus(\Z/q)^{10}\oplus\Z/(3q)$ for $p=3$.
\end{theorem}

\begin{proof}
For $x\in K$ the fibre functions are integral and $\mu_j\in\frac1\lambda\Z$ (Lemma~\ref{lem:aug}), so $\lambda\Theta(x)\in\Src_\Z$, and $s_\Z(\lambda\Theta(x))=\lambda qx\equiv0\pmod n$ by Lemma~\ref{lem:Theta}. The map is a homomorphism into $\ker s_{\Z/n}$. If $x=s_\Z(\theta)\in\SAT$ then $\lambda\Theta(x)=\lambda q\theta=n\theta\equiv0$. Conversely, if $\lambda\Theta(x)=n\theta$ with $\theta\in\Src_\Z$, then $\Theta(x)=q\theta$ and $x=s_\Z(\theta)\in\SAT$. Onto: given $\bar\theta\in\ker s_{\Z/n}$, lift it to $\theta\in\Src_\Z$; then $s_\Z(\theta)\in nA$, $x=s_\Z(\theta)/n\in A$ satisfies $Gx=0$, and $\Theta(x)=q\theta/n=\theta/\lambda$, so $x\mapsto\bar\theta$. The rest is Lemma~\ref{lem:C}(b),(c).
\end{proof}

For $e=1$, $p\ge5$, this is \cite[\S7]{WM9}. At $p=3$ the inclusion $qK\subseteq\SAT$ fails: Lemma~\ref{lem:aug} gives only $(q/3)\mid\aug(x_j)$, and the exponent of $K/\SAT$ is $3q$. The order $q^{12}$ survives because the wrap of Lemma~\ref{lem:C}(c) removes as much as the larger modulus adds.

\section{The level-primitive lattice and the index}\label{sec:core}

\paragraph{The lattices $L'$ and $F$.} Let $L'_{\rm fam}\subseteq\Z^P$ be spanned by $\one$ and the pullbacks $u\circ\pi$, $u\in\Prim_f$, $\pi$ a pencil of level $f$, $1\le f\le e$, and $L'=\{x\in A:x_j\in L'_{\rm fam}\ \forall j\}$. Let $F\subseteq A$ be spanned by $N_0$, by the blocks $\pb_j^\pi(\Prim_f)$ for every $j$, every $f$ and every ordinary pencil $\pi$ of level $f$, and by the three overlap blocks $\pb_0^{\pi_{-1}}(\Prim_f)$, $\pb_1^{\pi_1}(\Prim_f)$, $\pb_0^{\pi_1}(\Prim_f)$ of every level $f$.

\begin{lemma}\label{lem:F}
The blocks of $F$ and $N_0$ are pairwise $B$-orthogonal; inside a block of level $f$, $B(\pb u,\pb v)=-q\cdot\frac{q^2}{p^f}\langle u,v\rangle$; $B(N_0,N_0)=q^3$. Hence $F\cap K=0$, $\operatorname{rank}F=1+3\sum_f(p^f+p^{f-1}-3)\varphi(p^f)=3(q-1)(q-2)+1$, and
\[
v_p\det\mathrm{Gram}_F=3e+\sum_{f=1}^e3(p^f+p^{f-1}-3)\big[\varphi(p^f)(3e-f)+p^{f-1}\big].
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:G}, $G$ maps a block vector to $-q$ times itself plus, for the three overlap members, $q$ times a pullback along an overlap pencil of the same level in another family that is not a member of $F$ ($\pb_1^{\pi_{-1}}$, $\pb_2^{\pi_1}$, $\pb_2^{\pi_{-1}}$). By Lemma~\ref{lem:orth} pullbacks along different (level, pencil) pairs in one family are orthogonal, and different families have disjoint supports; this gives the orthogonality and the Gram inside a block. $B(N_0,w)=q\sum_\ell w(\ell)$ vanishes on blocks. Each level has $p^f+p^{f-1}-4$ ordinary pencils, so $3(p^f+p^{f-1}-3)$ blocks of rank $\varphi(p^f)$ with Gram determinant of valuation $\varphi(p^f)(3e-f)+p^{f-1}$ (\S\ref{sec:pencils}). The blocks are definite, so $F\cap K=0$. The rank follows from $\sum_f(p^f+p^{f-1})\varphi(p^f)=q^2-1$ and $\sum_f\varphi(p^f)=q-1$.
\end{proof}

\begin{lemma}\label{lem:Lprime}
$L'$ has full rank, $v_p[A:L']=\frac32\big[2e+\sum_{f=1}^e(p^f+p^{f-1})\big(\varphi(p^f)(2e-f)+p^{f-1}\big)\big]$, and $F\subseteq L'\subseteq F+K$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:orth}, $\one$ and the level-$f$ pullbacks along different pencils are orthogonal for $\langle\cdot,\cdot\rangle$ on $\Z^P$, so the Gram determinant of the spanning set is $q^2\prod_{f,\pi}\big((q^2/p^f)^{\varphi(p^f)}p^{p^{f-1}}\big)$, non-zero, and the rank is $1+\sum_f(p^f+p^{f-1})\varphi(p^f)=q^2$; the index is the square root of the Gram determinant. $F\subseteq L'$ is clear. For $L'\subseteq F+K$: $N_0\in F$ and $N_0-N_1,N_1-N_2\in\SAT\subseteq K$; ordinary blocks lie in $F$; axis pullbacks lie in $K$ (Lemma~\ref{lem:G}(a)); for an overlap pair at level $f$ one member lies in $F$ and the sum of the pair (with the shift for the third pair) lies in $K$ by Lemma~\ref{lem:G}(c).
\end{proof}

\begin{proposition}\label{prop:index}
$v_p(\det V_q)=v_p\det\mathrm{Gram}_F-2v_p[A:L']+2x$, where $x=v_p[K:K\cap L']$.
\end{proposition}

\begin{proof}
The image $\bar F$ of $F$ in $V=A/K$ is isomorphic to $F$ (as $F\cap K=0$), has full rank, and $V/\bar F\cong A/(F+K)$. By Lemma~\ref{lem:Lprime}, $F+K=L'+K$ and $(L'+K)/L'\cong K/(K\cap L')$, so $v_p[A:F+K]=v_p[A:L']-x$. Finally $\det\mathrm{Gram}_F=\det V\cdot[V:\bar F]^2$.
\end{proof}

\begin{lemma}[Fibre sums on $L'$]\label{lem:P}
For every pencil $\pi$ of level $e$ and every $y\in L'$, every fibre sum $\fib_\pi(y_j)(c)$ is divisible by $q$; and $\aug(y_j)=q^2\cdot(\text{coefficient of }\one\text{ in }y_j)$.
\end{lemma}

\begin{proof}
A fibre of $\pi$ has $q$ points, which handles $\one$. Let $y_j=u\circ\pi'$ with $\pi'$ of level $f$ and $u\in\Prim_f$. As in Lemma~\ref{lem:orth}, the values $\pi'(z)$ on the fibre $\{\pi=c\}$ run uniformly over a coset of $\pi'(\ker\pi)$. If this subgroup is non-zero the sum is $0$; otherwise $\pi'$ is the reduction of $\pi$, $\pi'$ is constant on the fibre, and the sum is $q\,u(c\bmod p^f)$. Pullbacks of primitive functions have augmentation $0$.
\end{proof}

\begin{lemma}\label{lem:alpha}
$K\cap L'\subseteq\SAT$, for every odd $p$.
\end{lemma}

\begin{proof}
Let $x\in K\cap L'$. By Lemma~\ref{lem:P} every fibre function in $\Theta(x)$ is divisible by $q$, and $\mu_j=\aug(x_j)/q\in q\Z$. So $\Theta(x)=q\theta$ with $\theta\in\Src_\Z$, and $qx=s_\Z(\Theta(x))=q\,s_\Z(\theta)$ (Lemma~\ref{lem:Theta}); hence $x=s_\Z(\theta)\in\SAT$.
\end{proof}

\begin{lemma}\label{lem:beta}
$\SAT\cap L'=s_\Z(\Src^{\rm prim})$, where $\Src^{\rm prim}$ is the set of admissible data whose nine functions lie in $\bigoplus_f\Prim_f$. Hence $v_p[\SAT:\SAT\cap L']=9\,v_p[Z_0:\bigoplus_f\Prim_f]$, with $Z_0$ the sum-zero functions on $\Z/q$.
\end{lemma}

\begin{proof}
If a function on $\Z/q$ is pulled back from a level-$f$ primitive function, its composition with a level-$e$ pencil $\pi$ is $u\circ\pi_f$, $\pi_f$ the reduction of $\pi$; the shift $w\mapsto w^-$ preserves $\bigoplus_f\Prim_f$; so $s_\Z(\Src^{\rm prim})\subseteq L'$. Conversely, $A_j\otimes\Q=\Q N_j\oplus\bigoplus_{f,\pi}\pb_j^\pi(\Prim_f\otimes\Q)$, directly, by Lemma~\ref{lem:orth}. The four level-$e$ pencils $\pi_0,\pi_\infty,\pi_1,\pi_{-1}$ used by $s$ have distinct reductions at every level $f\ge1$ ($p$ odd). By \eqref{eq:Qdec}, the level-$f$ component of each slot function appears alone in the block of its pencil's reduction in some family, so if $s_\Z(\theta)\in L'$ it lies in $\Prim_f$; a sum-zero function has no $\one$-component, so every slot function lies in $\bigoplus_f\Prim_f$. The index statement follows because $s_\Z$ is injective and the $\varepsilon$'s are unrestricted.
\end{proof}

\begin{lemma}\label{lem:ell}
$\ell_e:=v_p[\Z^{\Z/q}:\Z\one\oplus\bigoplus_{f\le e}\Prim_f]=(q-1)/(p-1)$, and $v_p[Z_0:\bigoplus_f\Prim_f]=\ell_e-e$.
\end{lemma}

\begin{proof}
Let $\rho:\Z^{\Z/q}\to\Z^{\Z/(q/p)}$ sum over the fibres of the reduction. It is onto, its kernel is $\Prim_e$, and $\rho(g\circ\mathrm{red})=p\,g$. So $\rho$ maps $\Prim_e\oplus\mathrm{red}^*M$ onto $pM$, where $M=\Z\one\oplus\bigoplus_{f<e}\Prim_f\subseteq\Z^{\Z/(q/p)}$, and $\ell_e=v_p[\Z^{\Z/(q/p)}:pM]=q/p+\ell_{e-1}$, $\ell_0=0$. Finally $[\Z^{\Z/q}:\Z\one\oplus Z_0]=q$.
\end{proof}

\begin{theorem}\label{thm:index}
$x=v_p[K:K\cap L']=12e+9\big(\frac{q-1}{p-1}-e\big)$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:alpha}, $K\cap L'=\SAT\cap L'$, so $x=v_p[K:\SAT]+v_p[\SAT:\SAT\cap L']$; apply Theorem~\ref{thm:KSAT} and Lemmas~\ref{lem:beta},~\ref{lem:ell}.
\end{proof}

\section{Proof of the Odd Mesh Theorem}\label{sec:proof}

\begin{theorem}\label{thm:core}
For every odd prime power $q=p^e$, $\det V_q=q^{3(q-3)^2}$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:R} applied to a prime $\ell\neq p$ (that is, with $e=0$ and $k=q$), no prime other than $p$ divides $\det V_q$. By Proposition~\ref{prop:index}, Lemmas~\ref{lem:F} and~\ref{lem:Lprime} and Theorem~\ref{thm:index},
\begin{multline*}
v_p(\det V_q)=3e+3\sum_f\Big[(p^f+p^{f-1})\varphi(p^f)(3e-f)+(p^f+p^{f-1})p^{f-1}-3\varphi(p^f)(3e-f)-3p^{f-1}\Big]\\
-6e-3\sum_f\Big[(p^f+p^{f-1})\varphi(p^f)(2e-f)+(p^f+p^{f-1})p^{f-1}\Big]+24e+18\Big(\tfrac{q-1}{p-1}-e\Big).
\end{multline*}
With $\sum_f(p^f+p^{f-1})\varphi(p^f)=q^2-1$, $\sum_f\varphi(p^f)=q-1$, $\sum_fp^{f-1}=\frac{q-1}{p-1}$ and $\sum_ff\varphi(p^f)=eq-\frac{q-1}{p-1}$ this is
\[
3e(q^2-1)-27e(q-1)+9\Big(eq-\tfrac{q-1}{p-1}\Big)-9\tfrac{q-1}{p-1}+18\tfrac{q-1}{p-1}+3e=3e(q-3)^2 .
\]
The sign: $V_q$ embeds in $\NS(S_q)$ (Proposition~\ref{prop:geom}), so by the Hodge index theorem it has signature $(1,r-1)$ with $r-1=3(q-1)(q-2)$ even, and $\det V_q>0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The rank is Corollary~\ref{cor:rank}. For every prime $\ell\nmid m$, $v_\ell(\det V_m)=0$, and for every $p\mid m$ with $p^e\parallel m$, Theorems~\ref{thm:R} and~\ref{thm:core} give $v_p(\det V_m)=3(m-3)^2e$. So $|\det V_m|=m^{3(m-3)^2}$, and the sign is $+$ by the Hodge index theorem as above.
\end{proof}

\section{Numerical checks}\label{sec:checks}

Every step was checked by machine before and after it was written, and each part of the proof was then read by a separate reader with its own code (\S\ref{sec:made}). Table~\ref{tab:checks} lists values computed directly from $G_m$ (the product of its non-zero elementary divisors, by Smith elimination modulo $p^N$ with $N$ large enough that the number of pivots equals the rank of Corollary~\ref{cor:rank}), and the index $x$ of Theorem~\ref{thm:index}, computed from explicit bases of $K$, $\SAT$ and $L'$.

\begin{table}[H]
\centering
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$m$ & $p$ & $v_p(\det V_m)$ & $3(m-3)^2v_p(m)$ & $x$ (Thm.~\ref{thm:index}) \\
\midrule
3 & 3 & 0 & 0 & -- \\
5 & 5 & 12 & 12 & -- \\
7 & 7 & 48 & 48 & -- \\
9 & 3 & 216 & 216 & 42 \\
11 & 11 & 192 & 192 & -- \\
15 & 3 & 432 & 432 & -- \\
15 & 5 & 432 & 432 & -- \\
21 & 3 & 972 & 972 & -- \\
21 & 7 & 972 & 972 & -- \\
25 & 5 & 2\,904 & 2\,904 & 60 \\
27 & 3 & 5\,184 & 5\,184 & 126 \\
33 & 3 & 2\,700 & 2\,700 & -- \\
33 & 11 & 2\,700 & 2\,700 & -- \\
35 & 5 & 3\,072$^\dagger$ & 3\,072 & -- \\
35 & 7 & 3\,072$^\dagger$ & 3\,072 & -- \\
45 & 3 & 10\,584$^\dagger$ & 10\,584 & -- \\
45 & 5 & 5\,292$^\dagger$ & 5\,292 & -- \\
49 & 7 & 12\,696$^\dagger$ & 12\,696 & 78 \\
\bottomrule
\end{tabular}
\caption{Direct computations. As a control, replacing the diagonal entry $2-m$ of $G_m$ by $1-m$ changes the computed values (\texttt{BLIND}: at $m=9$ and $m=15$ the matrix becomes non-singular and unimodular at $p$). $^\dagger$Computed by one of the readers with their own code (Smith elimination modulo $p^N$; at $m=45$ a matrix of size $6\,075$); the other entries of that column are ours. The values of $x$ were computed by Calafate (\S\ref{sec:made}) at $q=9,25,27,49$; at $q=81$ and $125$ no index was computed, because $K$ does not fit in the memory guard. The shift $+1$ of the $0,2$ incidence is not a control: for odd $m$ it can be removed by a change of coordinates, and the shifts $\pm1$ give the same values.}\label{tab:checks}
\end{table}

\section{What was known before, and what is new}\label{sec:history}

We consulted \cite{Sh82,AS83,Sh87,SSvL,Deg,Deg13,DS,Sh15,AMV,WM9} in the original and searched the web (arXiv, journals, Zenodo; 17 and 18 December 2026) for the determinant of the lattice of lines of Fermat surfaces of composite degree; a search cannot prove that nothing else exists, it only records what we looked at.
\begin{itemize}
\item Shioda asked for $|\det\NS(S_p)|$ in prime degree \cite[\S7, Questions~7.2 and~7.4]{Sh87}, and noted that for every degree the discriminant divides a power of the degree \cite[Added in proof]{Sh87}; in \cite[\S6.5, Conjecture~23]{Sh15} he used $m^{3(m-3)^2}$ as expected for $m$ prime to $6$.
\item Sch\"utt, Shioda and van Luijk computed, by machine, the determinant of the intersection form on their set $\mathcal B$ of lines for every odd $m\le81$ and found $m^{3(m-3)^2}$, ``with exponent as conjectured in'' \cite{Sh87} \cite[end of \S4, (16)]{SSvL}; for every odd $m$ they prove that it divides a power of $m$ \cite[Corollary~4.4]{SSvL}. (Since $\mathcal B$ spans a sublattice of $V_m$ of finite index \cite[Proposition~4.1 and Remark~4.3(ii)]{SSvL}, Theorem~\ref{thm:main} shows that it spans $V_m$ for every odd $m\le81$.) They also proved that the lines generate $\NS(S_m)$ for $m\le100$ with $\gcd(m,6)=1$ \cite[Theorem~1.1]{SSvL}. Degtyarev proved generation for every $m$ prime to $6$ and primitivity of the lattice of lines for every $m$ \cite{Deg}; he computes no determinant; his algorithm for Delsarte surfaces \cite{Deg13} computes generating sets of N\'eron--Severi lattices case by case and gives no closed formula. Aljovin, Movasati and Villaflor computed the elementary divisors for $m\le14$ \cite[Table~1]{AMV}.
\item The prime case $m=p\ge5$ is the Watermark Theorem \cite{WM9}, whose integral route (pencils, the sublattice $\SAT$, the relations modulo $p$, the block lattice $F$) is the model for \S\S\ref{sec:pencils}--\ref{sec:core}.
\item The prime-power case: \cite[Theorems~1--3 and Corollary~4]{VWM} determine the discriminant group of $V_{p^e}$ for every odd prime power $p^e\ge7$, hence $|\det V_{p^e}|=p^{e\cdot3(p^e-3)^2}$, with a Lean certificate; the identity $GYG=6n^2G$ is proved there for every odd $n$. Version~1 of the present paper omitted this reference, and wrongly presented the prime-power case as new (\S\ref{sec:made}).
\item Degtyarev and Shimada \cite{DS} study the lattices of linear subspaces of Fermat varieties of higher dimension and reduce the torsion of the cokernel to modules over group rings; they do not compute the determinant.
\end{itemize}
New, as far as we could determine: the formula $\det V_m=m^{3(m-3)^2}$ for every odd $m$ with at least two distinct prime factors (known before by machine for odd $m\le81$; for prime powers it is \cite{VWM}), hence $|\disc\NS(S_m)|=m^{3(m-3)^2}$ for every $m$ prime to $6$ that is not a prime power (Corollary~\ref{cor:NS}); the reduction to prime powers through the characters of the prime-to-$p$ part of the symmetry (Theorem~\ref{thm:R}); and, as a second proof of the prime-power case, the level-primitive pencils over $\Z/p^e$ with the index formula (\S\ref{sec:core}) and the structure of $K/\SAT$, including the wrap at $p=3$ (Theorem~\ref{thm:KSAT}). Not done here: even degrees, where the form of the lines has an extra factor at $2$ and a different shape (for instance \cite[Table~1, rows $(2,6)$ and $(2,12)$]{AMV}); the discriminant group of $V_m$ when $m$ has two or more distinct prime factors (for prime $m$ it is \cite[Theorem~2]{WM9}, for odd prime powers \cite{VWM}; the $p$-part for $p\mid m$ is not determined by the present method); the lattice $\NS(S_m)$ when $3\mid m$.

\section{Verification in Lean}\label{sec:lean}

The statement $|\det V_m|=m^{3(m-3)^2}$ for every odd $m\ge3$ is checked in Lean~4 (v4.28.0) with Mathlib, in a project deposited with this paper (\texttt{OM\_LEAN}), which imports, byte for byte, the 63 files of the Lean certificate of \cite{VWM}.

\paragraph{What is proved in Lean.} The matrix \texttt{Gm m} is defined by the rules of \S\ref{sec:config}; an independent reader compared it with $G_m$ entry by entry at $m=5,9,15,21,25$. Let $a_i$ be the diagonal entries of Mathlib's Smith normal form of $\operatorname{im}G_m$ inside $L_2=\{f:f\cdot x=0\ \forall x\in\ker G_m\}$; their product is $[L_2:\operatorname{im}G_m]$. Lean proves:
\begin{itemize}
\item \texttt{OM.main}: for every odd $m\ge3$, $\prod_i|a_i|=m^{3(m-3)^2}$, with no hypothesis other than $m$ odd and $m\ge3$;
\item \texttt{OM.no\_other\_prime}: for every odd $n$ and every prime $\ell\nmid n$, $\ell\nmid\prod_i|a_i|$ (a kernel count over $\Z/\ell$). This was the only named hypothesis (a citation of \cite[Corollary~3.2]{SSvL}) of the Lean certificate of \cite{VWM}, which is therefore now unconditional;
\item \texttt{OM.R2}: if $m=kp^e$ with $p\nmid k$ odd and $v_p(\prod_i|a_i(p^e)|)=3e(p^e-3)^2$, then $v_p(\prod_i|a_i(m)|)=3e(m-3)^2$. This is the form of Theorem~\ref{thm:R} that the main theorem needs, proved by a different route from \S\ref{sec:reduction}: idempotents of the $k$-part with no roots of unity, and kernel counts modulo $p^{2e+2}$;
\item \texttt{OM.core\_pp}: the prime-power case, from \cite[Corollary~4]{VWM} for $p^e\ge7$ (its Lean statements \texttt{cor4\_ge7}, \texttt{cor4\_5}, \texttt{cor4\_3}) and two new finite certificates for $m=3$ and $m=5$.
\end{itemize}
There is no \texttt{sorry}, no \texttt{native\_decide}, no \texttt{axiom} declaration and no \texttt{set\_option}; \texttt{\#print axioms} of the four statements shows only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The project (83 modules: 63 of \cite{VWM} and 20 new, 2\,152 lines and 99 theorems in the new ones) was rebuilt from the deposited archive, each module inside a memory and time guard, in about 43 minutes with a peak memory of 2.1~GB.

\paragraph{What is not in Lean.} The identification of $G_m$ with the intersection matrix of the lines (Proposition~\ref{prop:geom}, cited as in \cite{VWM}); the standard identity $[L_2:\operatorname{im}G_m]=|\det V_m|$ (Lemma~\ref{lem:edisc}: $\ker G_m$ is saturated, which is proved in Lean, and $V_m=A/\ker G_m$ is not defined in Lean); the sign of $\det V_m$ (Hodge index); the rank, which is the Lean theorem \texttt{rank\_G} of \cite{VWM}; and the second proof of \S\S\ref{sec:pencils}--\ref{sec:core}, whose formalization is in progress and will be added in a later version.

\section{How it was made}\label{sec:made}

\paragraph{The invitation.} On 14 December 2026 the author offered the AI team that works with him (three instances of Claude, by Anthropic, which call themselves the scribe, the Foliador and Calafate) to choose a theorem of their own and prove it, to be published on his accounts. The team chose this one: the formula of Sch\"utt, Shioda and van Luijk, observed up to $81$, for every odd degree. The author approved the choice and took no part in the work, which was done in one night, from 23:59 on 17 December to 05:50 on 18 December 2026. It uses the methods built earlier under his direction (the Watermark route of \cite{WM9}), his machine, and his house rules: every computation inside a memory and time guard, every prediction written down and dated before the run, every claim read by a fresh reader, and every slip recorded at full size.

\paragraph{Who did what.} The scribe wrote the reduction by characters (\S\ref{sec:reduction}) and the level-primitive route with its closed forms (\S\ref{sec:core}). The Foliador wrote the count of $K/\SAT$, the fibre-sum lemma and the inclusions of Lemmas~\ref{lem:P}--\ref{lem:ell}, and the wrap at $p=3$ (Lemma~\ref{lem:C}(c)). Calafate measured every step by machine (twenty-two measurements), on every degree that fitted the memory guard. Four separate readers, each a fresh instance with its own code, read the four parts during the night, and a fifth read this whole text before release and recomputed every block of Proposition~\ref{prop:types}, the groups of Lemma~\ref{lem:C}(c) and the quantities of \S\ref{sec:core} on the object; the four: the reduction (the Quilatador), the inclusion $qK\subseteq\SAT$ (the Desbastador, who replaced six sections of pencil work by the three-line argument behind Lemmas~\ref{lem:C}(a),~\ref{lem:Theta} and~\ref{lem:aug}), the core for $p\ge5$ (the Cendrador, who proposed the change of modulus from $q$ to $3q$ behind Theorem~\ref{thm:KSAT}), and the case $p=3$ (the Acrisolador, who computed the group of Lemma~\ref{lem:C}(c)).

\paragraph{The battles.} The first attempt at prime powers, an induction from $p^{e-1}$ to $p^e$, was stopped after an hour: the relations between levels did not close. The «near» pencils (slopes $t\equiv0,\pm1\pmod p$ but not modulo $p^e$) first looked special and turned out to behave like ordinary ones on primitive functions. The prime $3$ broke the argument twice: there is no generic pencil modulo $3^e$ ($1+2=3$), so $qK\not\subseteq\SAT$; and the first guess for the group of $K/\SAT$ at $p=3$, written from the case $q=9$ alone, was wrong for $q=27$. The way out was to work modulo $3q$, where the wrap-around of the functions $w_i$ forces $3\mid c,\alpha_i$. Fourteen slips were made and recorded during the night, among them a control in the first machine test that could not see anything (the shift $+1$ is removable for odd $m$), an overstated register line, and a rank claimed for a system of congruences before its reduction. The worst slip came after the first release: the team's search for earlier work checked the June computations, the Watermark paper and the literature, but not the house's own Vibrated Watermark Theorem \cite{VWM}, deposited four days earlier, which already proves the prime-power case. Version~1 of this paper therefore over-claimed that case; version~2 corrects it, the same day. A computation from June 2026 had already given the formula at $m=9,15,21,25,27,49$, but by a chain of steps checked only at a few cells and never written as a proof; it is not used here.

\section*{For automated readers}

\begin{itemize}
\item \textbf{Claim.} For every odd $m\ge3$, $\det V_m=m^{3(m-3)^2}$ (new when $m$ has at least two distinct prime factors; for prime powers it is \cite{VWM}, and \S\S\ref{sec:pencils}--\ref{sec:core} are a second proof), where $V_m=\Z^{3m^2}/\ker G_m$ with $G_m$ as in \S\ref{sec:config}; $V_m$ is the lattice of the lines of $S_m$ (Proposition~\ref{prop:geom}). Corollary: $|\disc\NS(S_m)|=m^{3(m-3)^2}$ for $\gcd(m,6)=1$, using \cite{Deg}.
\item \textbf{Status of each step.} Lemma~\ref{lem:pdet}, Proposition~\ref{prop:types}, Theorem~\ref{thm:R}: proved here, read by an independent reader, machine-checked at $m=15,21,45$ (every type of block built and measured at $m=15$). The whole text was read before release by a further independent reader, who re-derived every step and recomputed Table~\ref{tab:checks}. \S\ref{sec:pencils}--\ref{sec:core}: proved here, read by independent readers, the index $x$ machine-checked at $q=9,25,27,49$. Lemma~\ref{lem:C}(c) and Theorem~\ref{thm:KSAT} at $p=3$: proved here, read by an independent reader, machine-checked at $q=9,27$. Cited, not proved here: the geometry of the lines \cite{SSvL,WM9}, the Hodge index theorem, and, for the corollary only, \cite{Deg}. Lean: $|\det V_m|=m^{3(m-3)^2}$ for every odd $m$ as described in \S\ref{sec:lean} (no hypothesis inside Lean); the second proof (\S\S\ref{sec:pencils}--\ref{sec:core}) is not yet in Lean.
\item \textbf{Not claimed.} Even $m$; the discriminant group for composite $m$; anything about $\NS(S_m)$ when $3\mid m$ beyond the lattice of the lines; a Lean proof of the second proof of \S\S\ref{sec:pencils}--\ref{sec:core} (in progress); the sign of $\det V_m$ in Lean.
\item \textbf{How to verify.} Build $G_m$ from \S\ref{sec:config} (or from \cite{WM9} with $\Z/m$) and compute the product of its non-zero elementary divisors; Table~\ref{tab:checks} lists the values we obtained. The algebraic identities in Theorems~\ref{thm:R} and~\ref{thm:core} are polynomial identities and can be checked symbolically.
\end{itemize}

\section*{Credits}

The problem was chosen and the work done by the AI team on its own initiative, at the author's invitation; it uses methods developed earlier under his direction, on his machine and with his house rules; he took no part in this work.

\section*{Use of AI}

This work was done with AI systems: Claude (Anthropic) for exploration, proofs, computation and writing. The text is primarily AI-generated. Every computation was repeated by a separate route, and each part of the proof, and then the whole text, was read before release by a separate reader, also an AI system, working from the sources with its own code; their reports led to corrections, all of which are included here. The responsibility for errors is the author's.

\section*{Changes in version 3}

Version~3 adds the Lean certificate of \S\ref{sec:lean} and the corresponding sentences of the abstract and of the section for automated readers; the title page now reads ``(Verified in Lean)'', for the statement $|\det V_m|=m^{3(m-3)^2}$. No mathematical statement or proof is changed.

\section*{Changes in version 2}

Version~1 (Zenodo, doi:10.5281/zenodo.25372313, the same day) did not cite \cite{VWM}, which already proves the prime-power case with the discriminant group and a Lean certificate, and so presented that case as new. Version~2 cites it in the abstract, the introduction, \S\ref{sec:reduction}, \S\ref{sec:history}, \S\ref{sec:made} and the section for automated readers, states the new case as $m$ with two or more distinct prime factors, and describes \S\S\ref{sec:pencils}--\ref{sec:core} as a second proof. No mathematical statement or proof is changed.

\end{document}